\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{indentfirst,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\vbf}{\mathbf v}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\F}{\mathscr F}
\newcommand{\gb}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}
\title{The support conjecture for rank-two quantum triangular bases}
\author{Qiyue Tang}
\date{September 28, 2026}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
We prove Conjecture 11 of Lee, Li, Rupel, and Zelevinsky on the support
of triangular basis elements in rank-two quantum cluster algebras.
\end{abstract}
\section{Introduction}

The triangular basis of a quantum cluster algebra is characterized by
bar invariance and triangularity with respect to a standard monomial
basis. These conditions determine its elements algebraically, but do
not directly describe their Laurent expansions. In rank two, a concrete
form of this problem asks which lattice points occur in the expansion
of a basis element and how its coefficient degrees depend on those
points.

Berenstein and Zelevinsky constructed triangular bases for acyclic
quantum cluster algebras and proved their seed independence in rank two
\cite{BZ}. Lee, Li, Rupel, and Zelevinsky formulated an explicit support
conjecture in terms of a quadratic inequality \cite[Conjecture 11]{LLRZ}.
Li proved that conjecture when the two exchange parameters are equal,
using Nakajima's quiver varieties \cite[Theorem 1.2]{Li23}. The equal
parameter case admits a geometric coefficient formula in which
dimensions of graded multiplicity spaces supply the Laurent
coefficients. Unequal parameters require two different degree scales,
and the geometric construction must account for both.

Fix positive integers \(b,c\) and an invertible formal parameter \(\vbf\).
We work over \(\Z[\vbf^{\pm1}]\). Let \(\mathcal A(b,c)\) be the
coefficient-free rank-two quantum cluster algebra with initial quantum
torus
\[
 X_2X_1=\vbf^2X_1X_2,\qquad
 X^{(i,j)}=\vbf^{ij}X_1^iX_2^j.
\]
Here \(i,j\in\Z\). Its cluster variables \(X_k\), indexed by \(k\in\Z\), satisfy
\[
 X_{k+1}X_{k-1}=1+\vbf^{d_k}X_k^{d_k},
 \qquad d_k=
 \begin{cases}b,&k\text{ odd},\\c,&k\text{ even}.\end{cases}
\]
The bar involution, denoted by an overline, fixes every normalized monomial \(X^{(i,j)}\)
and sends \(\vbf\) to \(\vbf^{-1}\); on products it reverses the order
of the factors. For integers \(A,B\), write \(C[A,B]\) for the triangular basis element
pointed at \((A,B)\), so that
\begin{equation}\label{eq:pointed}
 C[A,B]=\sum_{p,q\geq0} e(p,q)X^{(bp-A,cq-B)},\qquad e(0,0)=1.
\end{equation}
The sum runs over nonnegative integers \(p,q\), is finite, and has
\(e(p,q)\in\Z[\vbf^{\pm1}]\). Its support is the set of pairs
\((p,q)\) for which \(e(p,q)\ne0\).
Here \(p,q\) index the normalized torus monomials, whereas each
\(e(p,q)\) is itself a Laurent polynomial in the formal variable
\(\vbf\). For a finite Laurent polynomial
\(f(\vbf)=\sum_{k\in\Z}a_k\vbf^k\), with \(a_k\in\Z\), and an
integer \(d\), we write
\[
 [\vbf^d]f(\vbf):=a_d,\qquad
 \deg_{\vbf}f:=\max\{k\in\Z:a_k\ne0\}\quad(f\ne0).
\]
Thus \([\vbf^d]\) extracts the coefficient of \(\vbf^d\);
it returns zero if that power is absent. The degree is the largest
exponent with nonzero coefficient, including when negative powers
occur, and we set \(\deg_{\vbf}0=-\infty\).
For example, if \(f(\vbf)=\vbf^2+3+\vbf^{-2}\), then
\[
 [\vbf^2]f=1,\qquad [\vbf^0]f=3,\qquad
 [\vbf^1]f=0,\qquad \deg_{\vbf}f=2.
\]
We use the same conventions for Laurent polynomials in an independent
formal variable \(z\), and omit the degree subscript when its variable
is determined by the polynomial.

\begin{theorem}\label{thm:main}
Let \(b,c,A,B\) be positive integers satisfying
\[
 cA^2-bcAB+bB^2\leq0.
\]
For the coefficients in \eqref{eq:pointed}, set
\[
 D(p,q)=cAq+bBp-bp^2-bcpq-cq^2.
\]
Then
\[
 e(p,q)\ne0
 \quad\Longleftrightarrow\quad
 0\leq p\leq B,\quad 0\leq q\leq A,\quad D(p,q)\geq0.
\]
At every point in this support,
\[
 \deg_{\vbf}e(p,q)=D(p,q),\qquad
 [\vbf^{D(p,q)}]e(p,q)=1.
\]
The coefficients are bar invariant. In particular, \(e(p,q)=1\)
whenever \(D(p,q)=0\) in the stated rectangle.
\end{theorem}

To produce the two degree scales, put \(g=\gcd(b,c)\), \(m=c/g\),
and \(n=b/g\). We use a complete bipartite quiver with \(m\) sinks,
\(n\) sources, and \(g\) arrows between each source and sink. An
automorphism cycles the sinks and the sources. Its graded trace on
Grassmannian cohomology replaces a parameter \(z\) by \(z^m\) and
\(z^n\), respectively; setting \(z=\vbf^g\) gives precisely
\(\vbf^c\) and \(\vbf^b\).

An equivariant family of transverse slices over a connected space
of choices identifies the multiplicity representations. Their traces
give the Laurent coefficients through triangular-basis uniqueness.
Three intersection-cohomology bounds and a residual support
restriction then reduce the leading-degree calculation to a convexity
inequality. We use the rank-stratum and constant-local-system results
of \cite{Li24}.

\subsection*{Use of generative AI}
The main results of this paper were generated using GPT-6-Astra and
the Danus system. The author supplied relevant references, checked the
manuscript, and revised its exposition.

\section{Preliminaries}
\subsection{The triangular basis and the bipartite quiver}

For a real number \(a\), write \([a]_+=\max(a,0)\). The standard monomials in the initial seed
are
\[
 M[A,B]=\vbf^{AB}X_3^{[A]_+}X_1^{[-A]_+}
                   X_2^{[-B]_+}X_0^{[B]_+}.
\]
The triangular basis is characterized by bar invariance and
\begin{equation}\label{eq:bz}
 C[A,B]-M[A,B]\in
 \mathcal L:=\bigoplus_{i,j\in\Z}\vbf\Z[\vbf]M[i,j].
\end{equation}
We use this global positive-lattice form of the characterization
\cite[\S4, P1--P2]{LLRZ}, as well as the seed independence
\cite[Theorem 1.6]{BZ}. The standard triangular order implies that
\(C[A,B]\) is pointed at \((A,B)\). Its expansion lies in the single
exponent class \((-A,-B)+(b\Z\oplus c\Z)\): the torus has this grading,
the bar preserves it, and uniqueness in \eqref{eq:bz} preserves the
class of the standard monomial.

For integers \(N\geq0\) and \(0\leq k\leq N\), let
\[
 \gb Nkz=\prod_{i=1}^k
 \frac{z^{N-i+1}-z^{-(N-i+1)}}{z^i-z^{-i}}
\]
be the symmetric Gaussian binomial coefficient. Its degree is
\(k(N-k)\), and its highest coefficient is one. We set it equal to
zero outside this range; the empty product for \(k=0\) is one.

Fix
\begin{equation}\label{eq:mn}
 g=\gcd(b,c),\qquad m=c/g,\qquad n=b/g.
\end{equation}
Let \(Q\) have \(m\) sinks and \(n\) sources, with \(g\) arrows from
each source to each sink. A sink is incident with \(b\) arrows and a
source with \(c\) arrows; arrows are counted with multiplicity in all
direct sums below. Let \(\sigma\) simultaneously cycle the sinks and
the sources, preserving the labels of the parallel arrows.
Since \(m,n\) are coprime, its order is \(mn\). Its invariant
dimension vectors are exactly the vectors constant on each side.

\subsection{Rank varieties and their resolutions}

For a general bipartite quiver, at
each vertex choose complex vector spaces \(W_i,W'_i\), of dimensions
\(w_i,w'_i\). Write \(w=((w_i,w'_i))_i\) for these framing dimensions.
All dimensions of varieties and framing spaces are over \(\mathbb C\).
For a sink \(\alpha\), a source \(\beta\), and an arrow
\(h:\beta\to\alpha\), consider
\[
 x_\alpha:W'_\alpha\longrightarrow W_\alpha,\qquad
 x_\beta:W_\beta\longrightarrow W'_\beta,\qquad
 y_h:W_\beta\longrightarrow W_\alpha .
\]
Their affine parameter space is denoted by \(E_w\). Let \(A_\alpha\)
be the horizontal concatenation of \(x_\alpha\) and the incoming
\(y_h\), and let \(A_\beta\) be the vertical concatenation of
\(x_\beta\) and the outgoing \(y_h\). For nonnegative integer
dimension vectors \(\nu=(\nu_i)_i\) and \(u=(u_i)_i\), define
\begin{align*}
 E_{\nu,w}&=\{p\in E_w:\rk A_i(p)\leq\nu_i\text{ for every }i\},\\
 E^\circ_{u,w}&=\{p\in E_w:\rk A_i(p)=u_i\text{ for every }i\}.
\end{align*}
Vector inequalities and differences are componentwise; \(u<\nu\)
means \(u\leq\nu\) and \(u\ne\nu\). We write \(\rk\), \(\im\),
\(\ker\), and \(\coker\) for rank, image, kernel, and cokernel.
The notation \(\Gr(k,V)\) denotes the variety of \(k\)-dimensional
linear subspaces of a vector space \(V\).
The flag variety \(\F_{\nu,w}\) parametrizes
\[
 X_\alpha\subset W_\alpha,\quad\dim X_\alpha=\nu_\alpha,\qquad
 X_\beta\subset W'_\beta\oplus
          \bigoplus_{h:\beta\to\alpha}X_\alpha,\quad
 \dim X_\beta=\nu_\beta.
\]
The incidence variety \(\widetilde\F_{\nu,w}\) consists of such flags
and matrices with \(\im A_i\subset X_i\). Forgetting the flags gives
a projective map
\[
 \pi_{\nu,w}:\widetilde\F_{\nu,w}\longrightarrow E_{\nu,w}.
\]
Its domain is a vector bundle over the two-stage Grassmann bundle
\(\F_{\nu,w}\), and hence is smooth. The fibre over zero is
\(\F_{\nu,w}\).

We use the following geometric facts
\cite[Lemmas 3.3, 3.6 and Proposition 3.7]{Li24}.
The stratum \(E^\circ_{u,w}\) is nonempty exactly when
\begin{equation}\label{eq:dominant}
 u_i\leq w_i,\qquad
 u_i\leq w'_i+\sum_{h:i-j}u_j.
\end{equation}
In the sum, \(h:i-j\) runs over all arrows incident with \(i\),
and \(j\) is the other endpoint, counting parallel arrows separately.
Such a vector is called dominant, and the set of these vectors is
\(\Dom(w)\). For a dominant vector, the stratum is smooth and
irreducible, its closure is \(E_{u,w}\), and \(\pi_{u,w}\) is
birational. All local systems in the decomposition theorem for
\(\pi_{\nu,w}\) are constant \cite[Theorem 4.1]{Li24}.
The result numbers referring to \cite{Li24} are those of its arXiv
version~1.

For the quiver in \eqref{eq:mn} we use the four-parameter frame
\[
 w=(a,a',d,d'),\qquad
 (\dim W_\alpha,\dim W'_\alpha)=(a',a),\quad
 (\dim W_\beta,\dim W'_\beta)=(d,d').
\]
All four entries are nonnegative integers. A uniform flag dimension
is written \(\nu=(x,y)\), with nonnegative integer entries \(x,y\)
at each sink and source, respectively. The flag variety is nonempty precisely for
\begin{equation}\label{eq:flag-range}
 0\leq x\leq a',\qquad 0\leq y\leq d'+cx.
\end{equation}
Its dimension and that of the incidence variety are
\begin{align}
 d_0(\nu,w)&=mx(a'-x)+ny(d'+cx-y),\label{eq:dimensions}\\
 \widetilde d(\nu,w)&=d_0(\nu,w)+mxa+nyd.\notag
\end{align}
The difference governing the normalized top fibre degree is
\begin{equation}\label{eq:F}
 F_w(x,y):=2d_0(\nu,w)-\widetilde d(\nu,w)
   =-mx^2+mbxy-ny^2+m(a'-a)x+n(d'-d)y.
\end{equation}

We also write \(F_w(\nu)=F_w(x,y)\) when \(\nu=(x,y)\).
When \(\nu,w\) are fixed, \(d_0\) and \(\widetilde d\) denote
the dimensions in \eqref{eq:dimensions}.

\subsection{Multiplicity spaces and equivariant traces}

All sheaves have rational coefficients. For a variety \(Z\),
\(\Q_Z\) is its constant sheaf; we omit \(Z\) when the domain is clear.
For a complex of sheaves \(K\), \(H^k(K)\) is its ordinary cohomology
in degree \(k\). The shift is normalized by
\(H^k(K[j])=H^{k+j}(K)\). For a map \(f\), \(Rf_*\) denotes
derived direct image and \(f^*\) denotes pullback.
The notation \({}^pH^k(K)\) denotes perverse cohomology, with respect
to the middle perversity, rather than ordinary cohomology. For an irreducible variety
\(Z\), we normalize \(\IC(Z)\) to restrict to
\(\Q[\dim Z]\) on its smooth locus; it is a perverse sheaf.
The decomposition theorem expresses the proper direct image from a
smooth variety as a sum of shifted intersection complexes. In our
case it has the form
\begin{equation}\label{eq:decomposition}
 K_{\nu,w}:=R\pi_{\nu,w*}\Q[\widetilde d]
 \simeq\bigoplus_{u,j}V^j_{\nu,u;w}\otimes\IC(E_{u,w})[j],
\end{equation}
Here \(u\in\Dom(w)\), \(u\leq\nu\), \(j\in\Z\), and
\(V^j_{\nu,u;w}\) is the finite-dimensional rational multiplicity
space of the indicated shifted intersection complex.
The map \(\pi_{\nu,w}\) is projective and its domain is smooth
and quasi-projective. We apply the decomposition and semisimplicity
theorem and relative hard Lefschetz in
\cite[Theorems 1.6.1 and 1.6.3]{dCM}.

For invariant framing dimensions, take each \(W_i,W'_i\) to be a
labelled copy of the standard complex vector space of its dimension.
Use the standard bases to identify copies on the same vertex orbit.
The automorphism \(\sigma\) transports matrices through these
identifications, preserving the parallel-arrow labels; it has order
dividing \(mn\). For invariant flag dimensions it also transports
the flags. For invariant \(u\), give \(\IC(E_{u,w})\) the equivariant
structure whose restriction preserves the constant section \(1\).
The space \(V^j_{\nu,u;w}\) is intrinsically the multiplicity of
\(\IC(E_{u,w})\) in the semisimple perverse sheaf
\({}^pH^{-j}(K_{\nu,w})\), and thus acquires a \(\sigma\)-action.
Let \(i_0:\{0\}\hookrightarrow E_{u,w}\) denote the inclusion
of the zero representation. The pullback \(i_0^*\IC(E_{u,w})\)
is its stalk complex at zero, and \(H^k\) denotes the cohomology
of this complex in degree \(k\). For a finite-dimensional
\(\sigma\)-representation \(V\), \(\Tr(\sigma\mid V)\) is the
trace of the linear operator induced by \(\sigma\) on \(V\).
Define
\begin{align}
 \rho_{\nu,u;w}(z)
   &=\sum_j\Tr(\sigma\mid V^j_{\nu,u;w})z^j,\label{eq:traces}\\
 P_{u,w}(z)
   &=\sum_k\Tr\bigl(\sigma\mid
            H^k(i_0^*\IC(E_{u,w}))\bigr)z^k.\notag
\end{align}
The sums run over integer cohomological degrees and are finite.
These Laurent polynomials have integral coefficients: a finite-order
rational linear operator has trace both rational and an algebraic
integer.

An invariant relatively ample class is obtained by summing an ample
class over the finite group. Relative hard Lefschetz is therefore
equivariant, giving
\begin{equation}\label{eq:palindrome}
 \rho_{\nu,u;w}(z)=\rho_{\nu,u;w}(z^{-1}).
\end{equation}
Moreover,
\begin{equation}\label{eq:strict-ic}
 P_{0,w}=1,\qquad
 P_{u,w}\in z^{-1}\Z[z^{-1}]\quad(u\ne0).
\end{equation}
Here \(0\) is the zero dimension vector. For the second assertion the strict support condition for the
intersection complex at the proper closed point \(0\) gives vanishing
in degrees at least zero. A nonzero rank variety here is a
positive-dimensional cone.

When a rank vector is not invariant, its orbit has length greater
than one. On the sum of the corresponding isotypic terms, \(\sigma\)
cyclically permutes distinct summands. Its trace on each stalk
cohomology degree is zero. Thus only uniform ranks \(u=(s,t)\)
contribute to the trace identities.

\section{Equivariant transverse slices}\label{sec:slices}

For uniform dominant \(u=(s,t)\), put
\begin{equation}\label{eq:resframe}
 w\ominus u=(a-s+bt,\ a'-s,\ d-t,\ d'-t+cs).
\end{equation}
The symbol \(\ominus\) denotes this residual-frame construction,
not componentwise subtraction. Dominance makes all four entries nonnegative. The following
comparison retains the action needed to compute traces.

\begin{lemma}\label{lem:slice}
Suppose \(\F_{\nu,w}\ne\varnothing\), \(u\in\Dom(w)\) is uniform,
and \(u\leq\nu\). With the equivariant structures fixed above, there
are graded representation isomorphisms for the cyclic group
\(\langle\sigma\rangle\) generated by \(\sigma\):
\[
 V^j_{\nu,u;w}\cong V^j_{\nu-u,0;w\ominus u}.
\]
Consequently \(\rho_{\nu,u;w}=\rho_{\nu-u,0;w\ominus u}\).
\end{lemma}

\begin{proof}
Let
\(S=E^\circ_{u,w}\). At \(p\in S\), set
\[
 U_\alpha=\im A_\alpha(p),\qquad
 K_\beta=\ker A_\beta(p),\qquad L_\beta=W_\beta/K_\beta .
\]
The arrow maps take values in \(U_\alpha\) and kill \(K_\beta\).
They induce a surjection and an injection
\begin{align*}
 S_\alpha:W'_\alpha\oplus
          \bigoplus_{h:\beta\to\alpha}L_\beta&\twoheadrightarrow U_\alpha,\\
 T_\beta:L_\beta&\hookrightarrow
          W'_\beta\oplus\bigoplus_{h:\beta\to\alpha}U_\alpha .
\end{align*}
The residual spaces are
\begin{equation}\label{eq:intrinsic}
 \begin{aligned}
 W^\perp_\alpha&=W_\alpha/U_\alpha,&
 (W'_\alpha)^\perp&=\ker S_\alpha,\\
 W^\perp_\beta&=K_\beta,&
 (W'_\beta)^\perp&=\coker T_\beta .
 \end{aligned}
\end{equation}
Their dimensions give \eqref{eq:resframe}. They form vector bundles
over \(S\), naturally transported by \(\sigma\).

Let \(\mathcal P\to S\) be the space of choices of splittings
\(W_\alpha=U_\alpha\oplus Z_\alpha\),
\(W_\beta=L_\beta\oplus K_\beta\), right inverses \(j_\alpha\) of
\(S_\alpha\), left inverses \(r_\beta\) of \(T_\beta\), and frames
of all four residual spaces in \eqref{eq:intrinsic}.
Here \(Z_\alpha\) is a chosen complement of \(U_\alpha\), and the
chosen splitting identifies the quotient \(L_\beta\) with a subspace
of \(W_\beta\). It is a smooth surjection with connected fibres, built from affine
bundles and general linear groups. Since \(S\) is smooth and
irreducible, \(\mathcal P\) is smooth and connected. Transporting all
choices gives it a finite-order \(\sigma\)-action. A residual frame
is an isomorphism from a fixed standard vector space to the
corresponding residual space. Transport these isomorphisms using
the same labelled standard copies. In the resulting coordinates,
\(\sigma\) permutes vertices and arrows and preserves the matrix
entries.

In these splittings the core matrices have the form
\[
 x_\alpha=\binom{Z_\alpha^0}{0},\qquad
 x_\beta=(Z_\beta^0\ \ 0),\qquad
 y_h=\begin{pmatrix}C_h&0\\0&0\end{pmatrix}.
\]
Here \(Z_\alpha^0:W'_\alpha\to U_\alpha\),
\(Z_\beta^0:L_\beta\to W'_\beta\), and \(C_h:L_\beta\to U_\alpha\)
are the nonzero core blocks. A residual representation consists of
\(\xi_\alpha:(W'_\alpha)^\perp\to W^\perp_\alpha\),
\(\xi_\beta:W^\perp_\beta\to(W'_\beta)^\perp\), and
\(Y_h:W^\perp_\beta\to W^\perp_\alpha\).
Let \(\iota_\beta:\coker T_\beta\to\ker r_\beta\) be the
isomorphism supplied by the splitting, and let \(1\) denote the
identity on the relevant space. Extend and lift the framing maps by
\[
 R_\alpha=\xi_\alpha(1-j_\alpha S_\alpha),\qquad
 R_\beta=\iota_\beta\xi_\beta.
\]
Thus
\(R_\alpha j_\alpha=0\) and \(r_\beta R_\beta=0\). Write
\[
 R_\alpha=(Z'_\alpha,C''_h)_h,\qquad
 R_\beta=(Z'_\beta,C'_h)_h^{\mathrm{vert}}.
\]
The primes label blocks: \(Z'_\alpha:W'_\alpha\to Z_\alpha\),
\(C''_h:L_\beta\to Z_\alpha\), \(Z'_\beta:K_\beta\to W'_\beta\),
and \(C'_h:K_\beta\to U_\alpha\). A row concatenates the blocks
horizontally, and the superscript \(\mathrm{vert}\) concatenates them
vertically, in the fixed arrow order.
The map \(\Phi:\mathcal P\times E_{w\ominus u}\to E_w\) is
defined by
\begin{equation}\label{eq:Phi}
 x_\alpha=\binom{Z_\alpha^0}{Z'_\alpha},\qquad
 x_\beta=(Z_\beta^0\ \ Z'_\beta),\qquad
 y_h=\begin{pmatrix}C_h&C'_h\\C''_h&Y_h\end{pmatrix}.
\end{equation}
It is algebraic and equivariant.

We verify its rank formula. At a sink, decompose the core domain as
\(\im j_\alpha\oplus\ker S_\alpha\). The concatenated matrix takes
the block form
\[
 \begin{pmatrix}I&0&(C'_h)_h\\0&\xi_\alpha&(Y_h)_h\end{pmatrix}.
\]
Here \(I\) is the identity block of size \(u_\alpha\).
Eliminating \((C'_h)_h\) leaves the residual horizontal matrix.
At a source, decompose the core target as
\(\im T_\beta\oplus\ker r_\beta\). The matrix has block form
\[
 \begin{pmatrix}I&0\\0&\xi_\beta\\D_\beta&(Y_h)_h^{\mathrm{vert}}\end{pmatrix},
 \qquad D_\beta=(C''_h)_h^{\mathrm{vert}}.
\]
In this display \(I\) has size \(u_\beta\). Eliminating \(D_\beta\) leaves the residual vertical matrix;
the mixed term vanishes because \(r_\beta R_\beta=0\).
Let \(A_i^\perp\) be the concatenated residual matrix, defined by
the same rule as \(A_i\). Hence
\begin{equation}\label{eq:rankadd}
 \rk A_i(\Phi(p,\xi,Y))=u_i+\rk A_i^\perp(\xi,Y).
\end{equation}

The differential of \(\Phi\) is surjective along
\(\mathcal P\times\{0\}\). Indeed, the core blocks \(Z_i^0,C_h\)
vary freely. An arbitrary remaining sink block decomposes as
\[
 R=(Rj_\alpha)S_\alpha+R(1-j_\alpha S_\alpha).
\]
Its first term comes from deforming the image subspace as a graph,
and its second from \(\xi_\alpha\). At a source the corresponding
decomposition is
\[
 R=T_\beta(r_\beta R)+(1-T_\beta r_\beta)R,
\]
using the kernel graph and \(\xi_\beta\). The bottom-right arrow
blocks are the freely varying \(Y_h\). These are all tangent
directions of \(E_w\). Thus there is an invariant open
neighbourhood \(\mathcal O\) of \(\mathcal P\times\{0\}\) on which
\(\Phi\) is smooth.

Its relative dimension follows from the rank-stratum
dimension:
\[
 \dim S=\sum_i(w_i+w'_i)u_i-\sum_i u_i^2
        +\sum_{h:\beta\to\alpha}u_\beta u_\alpha
       =\dim E_w-\dim E_{w\ominus u}.
\]
Consequently the relative dimension is
\(e=\dim\mathcal P-\dim S\). Expanding the incidence dimensions
also gives
\begin{equation}\label{eq:shift}
 \widetilde d(\nu,w)+e
   =\dim\mathcal P+\widetilde d(\nu-u,w\ominus u).
\end{equation}
By \eqref{eq:rankadd}, every restriction to a rank upper bound is
a base change of this smooth map.

We next compare the flags. At a sink,
\(X_\alpha=U_\alpha\oplus X^\perp_\alpha\), where
\(X^\perp_\alpha=X_\alpha\cap Z_\alpha\) has dimension \(\nu_\alpha-u_\alpha\).
The incidence condition implies
\(C''_hL_\beta\subset X^\perp_\alpha\).
In the source target
\[
 \left(W'_\beta\oplus\bigoplus U_\alpha\right)
                 \oplus\bigoplus Z_\alpha
\]
write a vector as \((\zeta,\zeta')\) according to these two summands
and apply the unipotent map
\begin{equation}\label{eq:unipotent}
 (\zeta,\zeta')\longmapsto(\zeta,\zeta'-D_\beta r_\beta\zeta).
\end{equation}
It preserves the ambient space allowed for the flag, since
\(D_\beta L_\beta\subset\bigoplus X^\perp_\alpha\). It sends the
image of \(L_\beta\) to \((T_\beta L_\beta,0)\) and the image of
\(K_\beta\) to \((R_\beta,(Y_h)_h^{\mathrm{vert}})\). Quotienting by
\(T_\beta L_\beta\) gives exactly a residual source flag.
Conversely, take the full inverse image of a residual flag under
this quotient and then apply the inverse of \eqref{eq:unipotent}.
These operations are mutually inverse and algebraic.
They identify the pullback of \(\pi_{\nu,w}\) with the restriction
of \(\mathcal P\times\pi_{\nu-u,w\ominus u}\).
In particular, they form an equivariant Cartesian diagram.

Let \(p_2:\mathcal O\to E_{w\ominus u}\) be the second projection.
Restrict \(\Phi\) and \(p_2\) to the appropriate rank varieties.
Proper base change and \eqref{eq:shift} yield
\begin{equation}\label{eq:derivedcompare}
 \Phi^*K_{\nu,w}[e]\simeq
 p_2^*K_{\nu-u,w\ominus u}[\dim\mathcal P]
\end{equation}
equivariantly. Both shifted smooth pullbacks are perverse exact.
In perverse degree \(-j\), consider the summands with support
exactly \(\mathcal P\times\{0\}\). On the left, only
\(\IC(E_{u,w})\) contributes such a summand. Indeed,
\eqref{eq:rankadd} identifies the inverse image of \(E_{v,w}\)
with the residual rank bound \(v-u\) whenever \(v\geq u\).
For a dominant rank vector \(v\geq u\), the two inequalities
\[
 \begin{aligned}
 v_i-u_i&\leq w_i-u_i,\\
 v_i-u_i&\leq
 \left(w'_i+\sum_{h:i-j}u_j-u_i\right)
             +\sum_{h:i-j}(v_j-u_j)
 \end{aligned}
\]
are exactly the dominance inequalities for \(v-u\) in the
residual frame. Thus, for \(v>u\), its residual rank variety is
irreducible and positive-dimensional. Its product with
\(\mathcal P\), restricted to \(\mathcal O\), is an open subset
of that irreducible product. Shifted smooth pullback preserves
the intermediate extension defining its intersection complex,
so this term has that full support. For \(v=u\), the support
is \(\mathcal P\times\{0\}\); for \(v\not\geq u\), the inverse
image is empty. On the right, precisely the zero-rank summand
has the specified support.

The resulting isomorphism is
\[
 \IC(\mathcal P)\otimes V^j_{\nu,u;w}
 \simeq
 \IC(\mathcal P)\otimes V^j_{\nu-u,0;w\ominus u}.
\]
The multiplicity local systems are constant by
\cite[Theorem 4.1]{Li24}. Since \(\mathcal P\) is smooth,
\(\IC(\mathcal P)=\Q_{\mathcal P}[\dim\mathcal P]\).
Removing this common shift gives an equivariant isomorphism
of the constant local systems
\(\Q_{\mathcal P}\otimes V^j_{\nu,u;w}\) and
\(\Q_{\mathcal P}\otimes V^j_{\nu-u,0;w\ominus u}\).
Connectedness gives \(H^0(\mathcal P,\Q_{\mathcal P})=\Q\);
its generator \(1\) is fixed by \(\sigma\). Hence
\[
 H^0(\mathcal P,\Q_{\mathcal P}\otimes V^j_{\nu,u;w})
   =V^j_{\nu,u;w}
\]
as \(\langle\sigma\rangle\)-representations, and the same
identification on the other side proves the assertion.
\end{proof}

\section{Trace formula and the triangular basis}
\subsection{The zero-fibre trace}

\begin{proposition}\label{prop:trace}
For a uniform \(\nu=(x,y)\) satisfying \eqref{eq:flag-range},
\begin{equation}\label{eq:zerotrace}
 \sum_{\substack{u\in\Dom(w),\,u\leq\nu\\u\text{ uniform}}}
 \rho_{\nu,u;w}(z)P_{u,w}(z)
 =
 z^{d_0-\widetilde d}
 \gb{a'}x{z^m}\gb{d'+cx}y{z^n}.
\end{equation}
\end{proposition}
\begin{proof}
The relative Schur classes of the tautological bundles give a
Leray--Hirsch basis for the two-stage Grassmann bundle
\(\F_{\nu,w}\). All degrees are even, and \(\sigma\) permutes
the classes by permuting vertices. For a cycle of length \(\ell\)
on \(\ell\) identical Grassmann factors, a tensor basis vector
contributes to the trace exactly when all its indices agree.
Its degree is then multiplied by \(\ell\). It follows that
\[
 \sum_k\Tr(\sigma\mid H^k(\F_{\nu,w}))z^k
   =z^{d_0}\gb{a'}x{z^m}\gb{d'+cx}y{z^n}.
\]
The same argument applies to the second stage because its relative
Schur classes are naturally transported under the arrow
direct-sum permutations.

To take traces in \eqref{eq:decomposition}, use the canonical
perverse filtration of \(K_{\nu,w}\). The stalk spectral sequence
of this filtration degenerates: the ordinary decomposition theorem
splits the object into its shifted perverse cohomology, so its
differentials vanish. The filtration itself is equivariant, and
trace is additive on the resulting filtered stalk cohomology.
This gives the sum of traces of the intrinsic isotypic terms.
Non-invariant rank orbits contribute zero. A shift \([j]\)
contributes \(z^{-j}\), which can be replaced by \(z^j\) using
\eqref{eq:palindrome}. Finally the normalization of \(K_{\nu,w}\)
contributes \(z^{-\widetilde d}\), proving \eqref{eq:zerotrace}.
\end{proof}

\subsection{Triangular-basis identification}
Set \(z=\vbf^g\), and define finite sums over
\eqref{eq:flag-range} by
\begin{align}
 G_w&=\sum_{x,y}\rho_{(x,y),0;w}(\vbf^g)
             X^{(a-a'+by,\ d-d'-cx)},\label{eq:G}\\
 S_w&=\sum_{x,y}\vbf^{-cxa-byd}
       \gb{a'}x{\vbf^c}\gb{d'+cx}y{\vbf^b}
             X^{(a-a'+by,\ d-d'-cx)}.\label{eq:S}
\end{align}
Equation \eqref{eq:palindrome} makes \(G_w\) bar invariant.
Fix a uniform dominant \(u=(s,t)\). The admissible pairs
\((x,y)\) with \(u\leq(x,y)\) satisfy
\[
 s\leq x\leq a',\qquad t\leq y\leq d'+cx.
\]
Under \((x,y)\mapsto(x-s,y-t)\), these inequalities become
\[
 0\leq x-s\leq a'-s,\qquad
 0\leq y-t\leq(d'-t+cs)+c(x-s).
\]
They give exactly the flag range for \(w\ominus u\), in both
directions. The monomial exponents in \eqref{eq:G} are unchanged
by this correspondence. Summing Proposition \ref{prop:trace}
and using Lemma \ref{lem:slice} therefore gives
\begin{equation}\label{eq:SG}
 S_w=G_w+\sum_{\substack{0\ne u\in\Dom(w)\\u\text{ uniform}}}
                  P_{u,w}(\vbf^g)G_{w\ominus u}.
\end{equation}
For each nonzero dominant \(u=(s,t)\), the nonnegative integer
\(a'+d\) decreases by \(s+t\). Thus \eqref{eq:strict-ic} allows
finite recursive inversion. Here \(\eta\) runs over the frames reached
by successive nonzero residual-frame operations, and \(q_{w\eta}\)
are the coefficients of the resulting finite expansion:
\begin{equation}\label{eq:inverse}
 G_w=S_w+\sum_\eta q_{w\eta}S_\eta,\qquad
 q_{w\eta}\in\vbf^{-1}\Z[\vbf^{-1}].
\end{equation}

For integers \(k_1,k_2\), the standard monomials in the adjacent
seed \((X_1,X_0)\), with the second vertex preceding the first, are
\[
 M'[k_1,k_2]=\vbf^{k_1k_2}
 X_2^{[-k_2]_+}X_0^{[k_2]_+}
 X_1^{[k_1]_+}X_{-1}^{[-k_1]_+}.
\]

\begin{proposition}\label{prop:identify}
The element \(G_w\) is the triangular basis element represented by
the standard monomial \(M'[a-a',d'-d]\) in the adjacent seed
\((X_1,X_0)\). In particular, it depends only on \(a-a'\) and
\(d'-d\).
\end{proposition}
\begin{proof}
Put
\[
 M_w^*=\vbf^{(a-a')(d'-d)}X_2^dX_0^{d'}X_1^aX_{-1}^{a'}.
\]
We first check
\begin{equation}\label{eq:barS}
 \overline{S_w}=M_w^*.
\end{equation}
The quantum binomial theorem gives
\[
 X_{-1}^{a'}=\sum_{x=0}^{a'}
       \gb{a'}x{\vbf^c}\vbf^{-cxa'}X_0^{cx}X_1^{-a'}.
\]
Move \(X_1^a\) past \(X_0^{cx}\) and expand
\[
 X_0^{d'+cx}=\sum_y\gb{d'+cx}y{\vbf^b}X^{(by,-d'-cx)}.
\]
The exponent of \(\vbf\) before the last normalization is
\((a-a')(d'-d)-cxa'+2acx\).
Multiplication on the left by \(X_2^d\) and on the right by
\(X_1^{a-a'}\) adds
\(dby+(d-d'-cx)(a-a')\).
Their sum is \(cxa+byd\), giving \eqref{eq:barS}.

The exchange relations also yield
\begin{align}
 M^*_{(a,a',d,d')}={}&M^*_{(a,a',d-1,d'-1)}\notag\\
 &+\vbf^{b(d+d'-1)}
       M^*_{(a+b,a',d-1,d'-1)},\quad d,d'>0,\label{eq:reduce1}\\
 M^*_{(a,a',d,d')}={}&M^*_{(a-1,a'-1,d,d')}\notag\\
 &+\vbf^{c(a+a'-1)}
       M^*_{(a-1,a'-1,d,d'+c)},\quad a,a'>0.\label{eq:reduce2}
\end{align}
These identities follow by replacing one \(X_2X_0\), respectively
one \(X_1X_{-1}\), by its exchange relation and commuting the
remaining powers. In both recurrences \(a'+d\) decreases.
Their terminal terms are the adjacent-seed standard monomials defined above.
The exponents multiplying the second terms of
\eqref{eq:reduce1}--\eqref{eq:reduce2} are strictly positive.
The first terms preserve \(a-a'\) and \(d'-d\). Define
\[
 \mathcal L'=\bigoplus_{k_1,k_2\in\Z}\vbf\Z[\vbf]M'[k_1,k_2].
\]
It follows that \(M_w^*\equiv M'[a-a',d'-d]\pmod{\mathcal L'}\),
and every \(M_w^*\) belongs to the \(\Z[\vbf]\)-span of the
\(M'[k_1,k_2]\). Take the bar of \eqref{eq:inverse}. Equations
\eqref{eq:barS} and \eqref{eq:palindrome} show that \(G_w\) is
in the cluster algebra, is bar invariant, and is congruent to
\(M'[a-a',d'-d]\) modulo \(\mathcal L'\).
The triangular-basis characterization proves the assertion.
\end{proof}

\begin{corollary}\label{cor:xbound}
For any four-parameter frame,
\[
 x>[a'-a]_+\quad\Longrightarrow\quad
 \rho_{(x,y),0;w}=0.
\]
\end{corollary}
\begin{proof}
By Proposition \ref{prop:identify}, subtracting \(\min(a,a')\)
from \(a,a'\) and \(\min(d,d')\) from \(d,d'\) preserves \(G_w\).
It also preserves the monomial exponents in \eqref{eq:G}, which
determine \((x,y)\) uniquely. The reduced sink dimension is
\([a'-a]_+\), so \eqref{eq:flag-range} gives the result.
\end{proof}

For the parameters of Theorem \ref{thm:main}, set
\begin{equation}\label{eq:special}
 w=(0,A,cA-B,0).
\end{equation}
The imaginary-root inequality implies \(cA-B>0\). Indeed, if
\(B\geq cA\), its left side is
\(cA^2+bB(B-cA)>0\). Corollary \ref{cor:xbound} shows that
every monomial of \(G_w\) has the form
\(X^{(bp-A,cq-B)}\), where \(p=y\geq0\), \(q=A-x\geq0\).
At \((x,y)=(A,0)\) the incidence variety is a point, with
coefficient one. Thus \(G_w\) is pointed at \((A,B)\), and seed
independence gives
\begin{equation}\label{eq:coeff}
 G_{(0,A,cA-B,0)}=C[A,B],\qquad
 e(p,q)=\rho_{(A-q,p),0;w}(\vbf^g).
\end{equation}

\section{Intersection-cohomology degree bounds}

From now on fix \eqref{eq:special}, and write
\[
 F_w(x,y)=-mx^2+mbxy-ny^2+mAx-n(cA-B)y,\qquad
 Q(s,t)=ms^2-mbst+nt^2.
\]
Uniform dominance becomes
\begin{equation}\label{eq:specialdom}
 s\leq A,\qquad t\leq cA-B,\qquad s\leq bt,\qquad t\leq cs.
\end{equation}
In particular, a nonzero dominant uniform vector has \(s,t>0\).

\begin{lemma}\label{lem:ICbounds}
For \(0\ne u=(s,t)\in\Dom(w)\), set
\[
 \begin{aligned}
 F_u&=-Q(s,t)+mAs-n(cA-B)t,\\
 F_u^{\mathrm{sw}}&=-Q(s,t)-mAs+n(cA-B)t,\\
 J_u&=-Q(s,t)-2mbst+mAs+n(cA-B)t.
 \end{aligned}
\]
Then
\begin{equation}\label{eq:ICbounds}
 \deg P_{u,w}\leq\min(-1,F_u,F_u^{\mathrm{sw}},J_u).
\end{equation}
\end{lemma}
\begin{proof}
If \(f:Y\to E_{u,w}\) is a projective birational resolution with
\(Y\) smooth, then \(\IC(E_{u,w})\) is a direct summand of
\(Rf_*\Q[\dim Y]\). Therefore its stalk at zero has degree at
most \(2\dim f^{-1}(0)-\dim Y\). Taking a trace cannot increase
this bound.

For \(f=\pi_{u,w}\), \eqref{eq:dimensions} gives \(F_u\).
Dualizing every map and exchanging sources and sinks gives a
second resolution. Its zero-fibre dimension is
\[
 nt(cA-B-t)+ms(bt-s),
\]
whereas its domain dimension is
\(-Q(s,t)+mAs+n(cA-B)t\). Twice the first expression minus the second
is \(F_u^{\mathrm{sw}}\).

For a third resolution choose an \(s\)-dimensional image subspace
at every sink and a codimension-\(t\) kernel subspace at every
source. Its base is
\[
 \prod_\alpha\Gr(s,W_\alpha)\ \times\
 \prod_\beta\Gr(cA-B-t,W_\beta).
\]
Let each arrow factor through the selected source quotient into
the selected sink image. Since both primed spaces in
\eqref{eq:special} are zero, this is a vector bundle of rank
\(mbst\). The base dimension is
\(mAs+n(cA-B)t-ms^2-nt^2\), and the total dimension is
\(-Q(s,t)+mAs+n(cA-B)t\). Over the full rank stratum the image and kernel
are uniquely determined, so this projective map is birational.
Its zero-fibre degree bound is \(J_u\). Combining these three
bounds with \eqref{eq:strict-ic} proves the lemma.
\end{proof}

\begin{lemma}\label{lem:pointdegree}
For every frame and every admissible \(\nu\),
\[
 \deg\rho_{\nu,0;w}\leq F_w(\nu),\qquad
 F_w(\nu)<0\ \Longrightarrow\ \rho_{\nu,0;w}=0.
\]
For the special frame \eqref{eq:special}, a nonzero
\(\rho_{\nu,u;w}\), \(u=(s,t)\), also satisfies
\begin{equation}\label{eq:resbound}
 x-s\leq[A-bt]_+.
\end{equation}
\end{lemma}
\begin{proof}
For ordinary multiplicities, a point-supported summand shifted by
\([j]\) contributes to normalized zero-fibre cohomology in degree
\(-j\). Relative hard Lefschetz gives its opposite shift as well.
Thus every shift with nonzero multiplicity satisfies
\(|j|\leq2d_0-\widetilde d=F_w(\nu)\). A negative value of
\(F_w(\nu)\) forces all point multiplicities to vanish. The trace
polynomial satisfies the same bound.

For the second assertion apply Lemma \ref{lem:slice} and
Corollary \ref{cor:xbound} to the frame
\[
 w\ominus u=(-s+bt,A-s,cA-B-t,-t+cs).
\]
The difference of its sink framing dimensions is \(A-bt\),
which gives \eqref{eq:resbound}.
\end{proof}

\section{Degree comparison}\label{sec:convex}

For the frame \(w=(0,A,cA-B,0)\), the three bounds in
Lemma \ref{lem:ICbounds} yield a strict degree comparison through
the following inequality.

\begin{lemma}\label{lem:convex}
Suppose \(A,B>0\) and \(cA-B>0\), and assume either \(bc>4\) and
\(cA^2-bcAB+bB^2<0\), or \(bc=4\) and \(B=cA/2\).
Let \(x,y,s,t\) be real numbers satisfying \(F_w(x,y)\geq0\) and
\begin{equation}\label{eq:realhyp}
 \begin{gathered}
 0<s\leq x\leq A,\qquad 0<t\leq y,\qquad
 s\leq bt,\quad t\leq cs,\quad t\leq cA-B,\\
 x-s\leq[A-bt]_+.
 \end{gathered}
\end{equation}
Define
\begin{align*}
 \Delta&=Q(s,t)+m(A-2x)s+n(2cx-2y-cA+B)t,\\
 L_2&=2[Q(s,t)-mxs+n(cx-y)t],\\
 L_3&=2[Q(s,t)+m(A-x)s+n(cx-y-cA+B)t],\\
 L_4&=2[ms^2+nt^2-mxs+n(cx-y-cA+B)t].
\end{align*}
Then at least one of
\[
 \Delta\geq0,\qquad L_2>0,\qquad L_3>0,\qquad L_4>0
\]
holds.
\end{lemma}
\begin{proof}
First let \(bc>4\). On \(0\leq x\leq A\), define
\[
 h(x)=\frac{cx-cA+B+\sqrt{(cx-cA+B)^2+4(c/b)x(A-x)}}2.
\]
The parameter inequality gives \(b(cA-B)>A\), and
\[
 h(0)=0,\qquad h(A)=B,\qquad h'(0)=\frac{cA}{b(cA-B)},
\]
\[
 h''(x)=\frac{2c(-cA^2+bcAB-bB^2)}
 {b^2((cx-cA+B)^2+4(c/b)x(A-x))^{3/2}}>0.
\]
Thus \(h\) is strictly increasing and strictly convex, and for
\(y\geq0\), \(F_w(x,y)\geq0\) is equivalent to \(y\leq h(x)\).

All four expressions have the common variable part
\(2m(bt-s)x-2nty\). Consequently,
\begin{equation}\label{eq:constants}
 \begin{aligned}
 &\left.\max\{\Delta,L_2,L_3,L_4\}\right|_{y=h(x)}
       =2m(bt-s)x-2nt\,h(x)\\
 &\quad+\max\bigl\{
 Q(s,t)+mAs-n(cA-B)t,\ 2Q(s,t),\\
 &\hspace{5em}2Q(s,t)+2mAs-2n(cA-B)t,\
                  2(ms^2+nt^2-n(cA-B)t)\bigr\}.
 \end{aligned}
\end{equation}
The four constant terms are independent of \(x\). The maximum
therefore has second derivative \(-2nt\,h''(x)<0\) and is
strictly concave.

If \(x=s\), substitution gives
\begin{equation}\label{eq:leftend}
 \begin{aligned}
 \Delta&=F_w(x,y)-n(y-t)(cs-cA+B-y+t),\\
 L_4&=2nt(cs-cA+B-y+t).
 \end{aligned}
\end{equation}
When \(L_4\leq0\), we have \(\Delta\geq F_w(x,y)\geq0\);
otherwise \(L_4>0\). This also handles \(A<bt\), because the
last inequality of \eqref{eq:realhyp} then forces \(x=s\).

Assume \(A\geq bt\). On the upper boundary with \(y\geq t\),
we have \(t\leq h(A)=B\). The inverse \(h^{-1}\) is defined on
\([0,B]\), and the admissible interval is
\[
 \max(s,h^{-1}(t))\leq x\leq s+A-bt.
\]
At a left endpoint with \(x=s\), use \eqref{eq:leftend}.
Otherwise \(y=t\), and
\[
 L_2=2m(x-s)(bt-s).
\]
This is positive when \(x>s\) and \(bt>s\). If \(x=s\),
then \(\Delta=F_w(x,y)\geq0\). If \(bt=s\), then
\(L_3=2ntB>0\).
If the maximum of the four quantities at this endpoint is zero,
these formulas also give \(\Delta=0\).

At the right endpoint \(x=s+A-bt\),
\begin{equation}\label{eq:rightend}
 \begin{aligned}
 \Delta&=F_w(x,y)-n(y-t)(cx-y+t-cA+B),\\
 L_3&=2nt(cx-y+t-cA+B).
 \end{aligned}
\end{equation}
If \(L_3\leq0\), then \(\Delta\geq F_w(x,y)\geq0\);
otherwise \(L_3>0\). If the maximum at this endpoint is zero,
the same formulas give \(\Delta=0\).

Strict concavity makes the maximum positive in the interior of
every nondegenerate admissible interval. Degenerate intervals are
covered by the endpoint calculations. Replacing \(h(x)\) by a
smaller \(y\) increases all four quantities by
\(2nt(h(x)-y)\), proving the assertion.

For \(bc=4\), we have \(B=cA/2\) and
\[
 F_w(x,y)=n(cx/2-y)(cA/2-cx/2+y).
\]
The hypotheses imply \(cx/2\geq y\). If \(cs=2t\), then
\(\Delta=2nt(cx/2-y)\geq0\). If \(cs<2t\), then
\[
 \frac{L_2}{2n}=(cs/2-t)^2+(cx/2)(t-cs/2)+t(cx/2-y)>0.
\]
If \(cs>2t\), then
\[
 \frac{L_3}{2n}=(cs/2-t)^2+\frac{c(A-x)}2(cs/2-t)
                         +t(cx/2-y)>0.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:strict}
For the frame \eqref{eq:special}, suppose \(F_w(\nu)\geq0\).
Every nonzero uniform rank \(u\) satisfies
\[
 \deg\bigl(\rho_{\nu,u;w}P_{u,w}\bigr)<F_w(\nu).
\]
\end{proposition}
\begin{proof}
Suppose \(\rho_{\nu,u;w}\ne0\).
Dominance, \(u\leq\nu\), and \eqref{eq:resbound} give
\eqref{eq:realhyp}. The imaginary-root condition is
\[
 cA^2-bcAB+bB^2\leq0.
\]
When \(bc<4\) there are no positive solutions; when \(bc=4\),
we have \(B=cA/2\). For an integer \(bc>4\), \(bc(bc-4)\)
is not a square. It is \(5\) when \(bc=5\), and for \(bc\geq6\)
it lies strictly between \((bc-3)^2\) and \((bc-2)^2\).
Equality in the displayed quadratic would make \(B/A\) a
rational root of a quadratic of discriminant \(bc(bc-4)\).
Thus the inequality is strict when \(bc>4\), and
Lemma \ref{lem:convex} applies.

By \eqref{eq:resframe},
\[
 \begin{aligned}
 \Delta&=F_w(\nu)-F_{w\ominus u}(\nu-u),\\
 L_2&=\Delta-F_u,\qquad
 L_3=\Delta-F_u^{\mathrm{sw}},\qquad
 L_4=\Delta-J_u .
 \end{aligned}
\]
Lemma \ref{lem:convex} gives
\[
 \min(-1,F_u,F_u^{\mathrm{sw}},J_u)<\Delta:
\]
if \(\Delta\geq0\), use \(-1<\Delta\); otherwise one of
the other three bounds is strictly smaller. Lemmas
\ref{lem:slice}, \ref{lem:ICbounds}, and \ref{lem:pointdegree}
give
\begin{align*}
 \deg(\rho_{\nu,u;w}P_{u,w})
 &\leq F_{w\ominus u}(\nu-u)
          +\min(-1,F_u,F_u^{\mathrm{sw}},J_u)\\
 &<F_w(\nu).\qedhere
\end{align*}
\end{proof}

\section{Proof of the support formula}\label{sec:main-proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
Use the frame \(w=(0,A,cA-B,0)\).
Set \(\nu=(x,y)=(A-q,p)\), so that the flag dimensions correspond
to the coefficient indices in \eqref{eq:coeff}. Expansion of the quadratic form gives
\begin{equation}\label{eq:DF}
 gF_w(A-q,p)=D(p,q).
\end{equation}
Equation \eqref{eq:coeff} and Lemma \ref{lem:pointdegree}
show that \(D(p,q)<0\) forces the coefficient to vanish whenever
the flag dimensions are admissible; outside that range it is zero
by definition.

Suppose now that \(0\leq q\leq A\), \(0\leq p\leq B\), and
\(D(p,q)\geq0\). We first check that \(0\leq y\leq cx\).
The nonnegative region is \(0\leq y\leq h(x)\), with \(h\)
as in Lemma \ref{lem:convex}; when \(bc=4\), \(h(x)=cx/2\).
The imaginary-root condition gives \(b(cA-B)>A\). For \(x>0\),
\[
 F_w(x,cx)=mx(A-b(cA-B)-x)<0,
\]
so the nonnegative root satisfies \(h(x)<cx\).
At \(x=0\), \(F_w(x,y)\geq0\) forces \(y=0\).
Hence \(y\leq cx\), and \(\F_{\nu,w}\) is nonempty.

The right side of \eqref{eq:zerotrace} becomes
\begin{equation}\label{eq:toptrace}
 z^{-ny(cA-B)}\gb Ax{z^m}\gb{cx}y{z^n}.
\end{equation}
Its highest degree is
\[
 -ny(cA-B)+mx(A-x)+ny(cx-y)=F_w(x,y),
\]
and its highest coefficient is one. Proposition \ref{prop:strict}
puts every contribution with \(u\ne0\) strictly below this degree.
Since \(P_{0,w}=1\), the remaining term satisfies
\[
 \deg_z\rho_{\nu,0;w}=F_w(\nu),\qquad
 [z^{F_w(\nu)}]\rho_{\nu,0;w}=1.
\]
Substitute \(z=\vbf^g\) and use \eqref{eq:DF}. This proves
nonvanishing, the degree formula, and the leading coefficient.

It remains to exclude the rest of the rectangle complement.
The character construction and Corollary \ref{cor:xbound}
already give \(p\geq0\) and \(0\leq q\leq A\).
The function \(h\) is increasing, with \(h(A)=B\).
Therefore \(p>B\) implies \(F_w(x,p)<0\),
and Lemma \ref{lem:pointdegree} gives zero.
Finally, \eqref{eq:palindrome} gives bar invariance.
A bar-invariant Laurent polynomial of highest degree zero is
constant, and the leading coefficient calculation makes that
constant one.
\end{proof}

\bigskip
{\small\noindent
Zhili College, Tsinghua University\par
\noindent Beijing 100084, China\par
\noindent\textit{Email:}
\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}\par}


\clearpage
\begin{thebibliography}{99}
\bibitem{BZ}
A. Berenstein and A. Zelevinsky,
\emph{Triangular bases in quantum cluster algebras},
Int. Math. Res. Not. IMRN 2014 (2014), no.~6, 1651--1688.
\href{https://arxiv.org/abs/1206.3586}{arXiv:1206.3586};
version~2.

\bibitem{dCM}
M. A. de Cataldo and L. Migliorini,
\emph{The decomposition theorem, perverse sheaves and the topology of
algebraic maps},
Bull. Amer. Math. Soc. (N.S.) 46 (2009), no.~4, 535--633.
\href{https://arxiv.org/abs/0712.0349v2}{arXiv:0712.0349}; version~2.

\bibitem{LLRZ}
K. Lee, L. Li, D. Rupel, and A. Zelevinsky,
\emph{Greedy bases in rank 2 quantum cluster algebras},
Proc. Natl. Acad. Sci. USA 111 (2014), no.~27, 9712--9716.
\href{https://arxiv.org/abs/1405.2311}{arXiv:1405.2311};
version~1.

\bibitem{Li23}
L. Li,
\emph{Nakajima's quiver varieties and triangular bases of rank-2
cluster algebras},
J. Algebra 634 (2023), 97--164.
\href{https://arxiv.org/abs/2208.12307}{arXiv:2208.12307};
version~2.

\bibitem{Li24}
L. Li,
\emph{Nakajima's quiver varieties and triangular bases of bipartite
cluster algebras},
in \emph{Representation Theory and Flag Varieties},
Contemp. Math. 837 (2026), 131--158.
\href{https://arxiv.org/abs/2405.08234}{arXiv:2405.08234}.
The result numbering used here refers to version~1 of the preprint.
\end{thebibliography}
\end{document}